\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{algorithm}
\usepackage{algpseudocode}

\hypersetup{
  pdftitle={Counting dense divisors: an efficient sieve-based algorithm},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\DeclareMathOperator{\lpf}{lpf}
\DeclareMathOperator{\gpf}{P}

\title{Counting dense divisors: an efficient sieve-based algorithm}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 13, 2026}

\begin{document}

\maketitle

\begin{abstract}
A positive integer $n=p_1^{e_1}\cdots p_k^{e_k}$ with $p_1<\dots<p_k$ is practical if every integer in $[1,n]$ is a sum of distinct divisors of $n$, and $t$-dense if the ratio of consecutive divisors of $n$ never exceeds $t$. By the criteria of Stewart and Sierpi\'nski and of Tenenbaum, both properties are decided prefix by prefix: with $n_{j}=p_1^{e_1}\cdots p_j^{e_j}$, the integer $n$ is practical exactly when $p_{j+1}\le\sigma(n_j)+1$ for all $j$, and $t$-dense exactly when $p_{j+1}\le t\,n_j$ for all $j$. The OEIS tabulates the number of practical integers up to $10^n$ only for $n\le10$, by testing every integer. I give an exact algorithm for these counts, and for the counts of $t$-dense integers, that never tests an integer outside a set of size $O(\sqrt x/\log x)$. Every integer $n$ factors uniquely as $n=mr$, where $m$ is the longest prefix of $n$ with the property and $r$ is $1$ or has all prime factors above $\theta(m)$, with $\theta(m)=\sigma(m)+1$ or $\theta(m)=tm$. Counting all integers by this factorisation gives the exact formula
\[
A(x)=\lfloor x\rfloor-\sum_{m}\#\{1<r\le x/m:\ \lpf(r)>\theta(m)\},
\]
in which $m$ runs over the integers with the property below $\sqrt x$. Each term is a value of Lucy's sieve at a stage determined by $\theta(m)$, so one sweep of the sieve, with the $O(\sqrt x/\log x)$ queries sorted by stage, evaluates the formula. I prove that the algorithm is exact, that it takes $O(x^{3/4})$ operations and $O(\sqrt x)$ words of memory, and that one table at $x=10^K$ gives the counts at all $10^k$ with $k\le K$ simultaneously. A C program computes the counts of practical integers and of $t$-dense integers for $t=2,\dots,9$ up to $10^{16}$: it gives $P(10^{16})=363\,426\,240\,501\,075$ for the practical integers in 18 minutes on one core. This extends the sequence A322257 from $11$ to $17$ terms, and gives new sequences for the $t$-dense integers, among them the counts for the sequences A174973 ($t=2$) and A196149 ($t=3$). The program agrees with exhaustive testing of all integers up to $10^8$ and with all published terms of A322257.
\end{abstract}



\newpage
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

An integer $n\ge1$ is \emph{practical} if every integer $k$ with $1\le k\le n$ is a sum of distinct divisors of $n$. The practical integers begin
\[
1,\ 2,\ 4,\ 6,\ 8,\ 12,\ 16,\ 18,\ 20,\ 24,\ 28,\ 30,\ 32,\ 36,\ 40,\ 42,\ \dots
\]
and form the sequence A005153 of the OEIS \citep{OEIS}. They were introduced by Srinivasan \citep{Srinivasan}, who observed that the notion matters for the representation of a rational number as a sum of distinct unit fractions with denominators dividing $n$. Margenstern \citep{Margenstern} collected the theory and conjectures on practical integers. Stewart \citep{Stewart} and Sierpi\'nski \citep{Sierpinski} gave the following characterisation. Write $n=p_1^{e_1}\cdots p_k^{e_k}$ with $p_1<\dots<p_k$ and $n_j=p_1^{e_1}\cdots p_j^{e_j}$, $n_0=1$. Then $n\ge2$ is practical if and only if
\begin{equation}\label{eq:stewart}
p_{j+1}\le\sigma(n_j)+1\qquad(0\le j<k).
\end{equation}
For $j=0$ this says $p_1=2$.

A second family is defined by the gaps between divisors. For a real $t\ge1$ the integer $n$ is \emph{$t$-dense} if $d_{i+1}\le t\,d_i$ for the consecutive divisors $d_1<\dots<d_\tau$ of $n$. Saias \citep{Saias} introduced these integers and Tenenbaum \citep{TenenbaumCrible} showed that $n$ is $t$-dense if and only if
\begin{equation}\label{eq:tenenbaum}
p_{j+1}\le t\,n_j\qquad(0\le j<k).
\end{equation}
The $2$-dense integers are the sequence A174973 and the $3$-dense integers are A196149. Every $2$-dense integer is practical.

Let $P(x)$ be the number of practical integers $n\le x$ and $D_t(x)$ the number of $t$-dense integers $n\le x$. Saias \citep{Saias} proved that $P(x)$ and $D_t(x)$ have the order of magnitude $x/\log x$. Weingartner \citep{Weingartner} proved that $P(x)\sim c\,x/\log x$ and $D_t(x)\sim c_t\,x/\log x$ with positive constants $c$ and $c_t$, and later \citep{WeingartnerConst} showed $1.33606<c<1.33609$. The analysis rests on the identity \eqref{eq:decomp} below, in which an integer is split into its longest practical prefix and a rough cofactor.

\subsection*{The problem}

The exact values $P(10^k)$ are the sequence A322257. Its eleven terms $P(10^0),\dots,P(10^{10})$ end at $582\,798\,892$. Testing every integer by \cref{eq:stewart} costs $O(x\log\log x)$ operations. For the $t$-dense integers I found no table of $D_t(10^k)$ in the OEIS. My question is the following.

\begin{quote}
\emph{Compute $P(x)$ and $D_t(x)$ exactly for $x$ far beyond the sieving range, without enumerating the integers up to $x$, and without enumerating the $P(x)$ practical integers.}
\end{quote}

Enumerating the practical integers by a tree on \cref{eq:stewart} costs $P(x)\asymp x/\log x$ operations, which is also out of reach at $10^{14}$.

\subsection*{The idea}

The condition \cref{eq:stewart} is a condition on a prefix $n_j$ and the next prime. Let $n$ be any integer and let $m=n_j$ be its longest prefix for which \cref{eq:stewart} holds at every step. Then $n=mr$, and either $r=1$, when $n$ is practical, or the least prime factor of $r$ exceeds $\sigma(m)+1$. Conversely, every pair $(m,r)$ of a practical $m$ and a cofactor $r$ with $\lpf(r)>\sigma(m)+1$ arises from exactly one $n$. Counting the integers up to $x$ by this decomposition gives
\begin{equation}\label{eq:idea}
\lfloor x\rfloor=\sum_{m\ \text{practical}}\bigl(1+N(\lfloor x/m\rfloor,\sigma(m)+1)\bigr),\qquad N(Y,z)=\#\{r:\ 2\le r\le Y,\ \lpf(r)>z\},
\end{equation}
so that the number of integers that are not practical is a sum of counts of rough integers. Three facts make \cref{eq:idea} computable.

\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Few terms.} A term is nonzero only if $m(\sigma(m)+2)\le x$, hence $m<\sqrt x$. There are $O(\sqrt x/\log x)$ practical integers below $\sqrt x$.
\item \emph{A rough count is a stage of Lucy's sieve.} The number $N(Y,z)$ equals the value at $Y$ of Lucy's sieve after the primes up to $z$ were removed, minus $\pi(\min(z,Y))$. Lucy's sieve works on the set of values $\lfloor x/k\rfloor$, and $Y=\lfloor x/m\rfloor$ is such a value.
\item \emph{Offline queries.} All stages are visited in increasing order during one sweep of the sieve, so the $O(\sqrt x/\log x)$ queries are sorted by their stage in advance and answered when the sieve reaches it. No $\phi$-function is evaluated.
\end{enumerate}

The same argument works with $\theta(m)=tm$ for the $t$-dense integers, and for every threshold function with two simple properties (\cref{sec:variants}).

\subsection*{Main results}

For the family of practical integers put $\theta(m)=\sigma(m)+1$ and for the $t$-dense integers $\theta(m)=tm$, $t\ge2$ an integer. Let $\cA_\theta$ be the set of integers $n\ge1$ with $p_{j+1}\le\theta(n_j)$ for all $j$. So $\cA_\theta$ is the set of practical integers for $\theta=\sigma+1$ and the set of $t$-dense integers for $\theta=t\cdot$. Let $A_\theta(x)=\#\{n\le x:n\in\cA_\theta\}$.

\begin{theorem}\label{thm:formula}
For every $x\ge1$,
\[
A_\theta(x)=\lfloor x\rfloor-\sum_{m\in\cA_\theta,\ m(\theta(m)+1)\le x}N\bigl(\lfloor x/m\rfloor,\theta(m)\bigr),
\]
and all $m$ in the sum satisfy $m<\sqrt x$.
\end{theorem}

\begin{theorem}\label{thm:main}
Let $K\ge1$ and $X=10^K$. \Cref{alg:main} returns $A_\theta(10^k)$ for every $0\le k\le K$ and every $\theta$ in a given finite list of the two kinds above. It needs $O(X^{3/4}+K\sqrt X/\log X)$ operations for each of the functions $\theta$ in the list, and $O(\sqrt X)$ words of memory together with a table of $O(\sqrt X\log\log X)$ bits.
\end{theorem}

\begin{theorem}\label{thm:values}
The values $P(10^k)$ and $D_t(10^k)$ for $t=2,\dots,9$ and $0\le k\le16$ are given in \cref{tab:prac,tab:dense}. In particular $P(10^{16})=363\,426\,240\,501\,075$.
\end{theorem}

\Cref{thm:values} is a computational statement. \Cref{sec:verification} explains the checks: the criteria against the definitions, the counts against exhaustive testing up to $10^8$ at $400$ pairs $(x,\theta)$, and the first eleven values against A322257.

\subsection*{Organisation}

\Cref{sec:prelim} proves the two criteria and the elementary lemmas. \Cref{sec:decomp} proves the decomposition and \cref{thm:formula}. \Cref{sec:lucy} connects rough counts with Lucy's sieve. \Cref{sec:algorithm} states the algorithm and proves \cref{thm:main}. \Cref{sec:impl,sec:verification,sec:results} describe the implementation, the checks and the data. \Cref{sec:variants} treats other threshold functions and \cref{sec:discussion} the limits of the method.

\section{Definitions and arithmetic lemmas}\label{sec:prelim}

Throughout, $p$ and $q$ denote primes, $\lpf(n)$ is the least prime factor of $n\ge2$ with $\lpf(1)=\infty$, $\gpf(n)$ is the greatest prime factor with $\gpf(1)=1$, $\pi(v)$ is the number of primes $\le v$, and $p_i$ is the $i$-th prime with $p_0=1$. For $n=p_1^{e_1}\cdots p_k^{e_k}$ with $p_1<\dots<p_k$ the \emph{prefixes} of $n$ are $n_j=p_1^{e_1}\cdots p_j^{e_j}$ for $0\le j\le k$.

\begin{definition}\label{def:theta}
A \emph{threshold function} is a map $\theta:\{1,2,\dots\}\to\{2,3,\dots\}$ such that
\begin{enumerate}[label=(T\arabic*),nosep]
\item $\theta(m)\ge m+1$ for all $m$;
\item $\theta(m)\le\theta(m')$ whenever $m\mid m'$;
\item $m p\,(\theta(mp)+1)\le m p'\,(\theta(mp')+1)$ for all $m$ and primes $p<p'$ with $p>\gpf(m)$.
\end{enumerate}
The set $\cA_\theta$ consists of $n=1$ and of all $n\ge2$ with $p_{j+1}\le\theta(n_j)$ for $0\le j<k$.
\end{definition}

\begin{lemma}\label{lem:examples}
The functions $\theta_\sigma(m)=\sigma(m)+1$ and $\theta_t(m)=tm$ for an integer $t\ge2$ are threshold functions. The set $\cA_{\theta_\sigma}$ is the set of practical integers and $\cA_{\theta_t}$ is the set of $t$-dense integers.
\end{lemma}

\begin{proof}
(T1): $\sigma(m)\ge m$ for $m=1$ and $\sigma(m)\ge m+1$ for $m\ge2$, so $\sigma(m)+1\ge m+1$, and $tm\ge2m\ge m+1$. (T2): $\sigma$ is increasing along divisibility and so is $m\mapsto tm$. (T3): for $\theta_\sigma$ the quantity is $mp\,(\sigma(m)(p+1)+2)$ and for $\theta_t$ it is $mp\,(tmp+1)$; both increase with $p$. The identification is the content of the criteria, which are proved in \cref{prop:stewart,prop:tenenbaum} below.
\end{proof}

The property (T3) is used only to prune the search of \cref{alg:enum}; \cref{thm:decomp,thm:formula} need only (T1) and (T2). Note that $\theta(1)=2$ for $\theta_\sigma$ and $\theta(1)=t$ for $\theta_t$.

\begin{lemma}\label{lem:divs}
Let $n=p_1^{e_1}\cdots p_k^{e_k}$ and $1\le j\le k$, $m=n_{j-1}$. A divisor $d$ of $n$ with $d<p_j$ divides $m$.
\end{lemma}

\begin{proof}
A prime factor of $d$ is at most $d<p_j$, so it is one of $p_1,\dots,p_{j-1}$, and its exponent in $d$ is at most its exponent in $n$.
\end{proof}

\begin{proposition}[Stewart, Sierpi\'nski]\label{prop:stewart}
An integer $n$ is practical if and only if $n\in\cA_{\theta_\sigma}$.
\end{proposition}

\begin{proof}
\emph{Necessity.} Let $n$ be practical and suppose $p_j>\sigma(m)+1$ for some $j$ with $m=n_{j-1}$. The integer $N=\sigma(m)+1$ satisfies $N<p_j\le n$. It is a sum of distinct divisors of $n$, all of which are at most $N<p_j$, so they divide $m$ by \cref{lem:divs}. Their sum is at most $\sigma(m)<N$, a contradiction.

\emph{Sufficiency.} Let $n\in\cA_{\theta_\sigma}$. I show by induction on $j$ that every integer in $[0,\sigma(n_j)]$ is a sum of distinct divisors of $n_j$. For $j=0$ the claim reads $[0,1]$. Let $m=n_{j-1}$, $s=\sigma(m)$, $p=p_j\le s+1$, $e=e_j$, and assume the claim for $m$. Let $W_u$ be the set of sums of distinct divisors of $m p^u$ of the form $dp^i$ with $d\mid m$, $0\le i\le u$. I claim $[0,s(1+p+\dots+p^u)]\subseteq W_u$ for $0\le u\le e$. For $u=0$ this is the hypothesis. For $u\ge1$ let $0\le N\le s(1+\dots+p^u)$ and $v=\min(s,\lfloor N/p^u\rfloor)$, $w=N-p^uv$. By the hypothesis $v$ is a sum of distinct divisors $d$ of $m$, and then $p^uv$ is a sum of the distinct divisors $dp^u$. If $v=\lfloor N/p^u\rfloor$ then $0\le w\le p^u-1\le s(p^u-1)/(p-1)=s(1+\dots+p^{u-1})$, because $p-1\le s$. If $v=s$ then $w=N-p^us\le s(1+\dots+p^{u-1})$. In both cases $w\in W_{u-1}$ by induction on $u$, and the divisors used for $w$ have exponent of $p$ at most $u-1$, so they differ from those used for $p^uv$. Hence $N\in W_u$. With $u=e$ and $\sigma(mp^e)=s(1+\dots+p^e)$ the claim for $n_j$ follows. For $j=k$ it gives every $N\le\sigma(n)$, in particular every $N\le n$.
\end{proof}

\begin{proposition}[Tenenbaum]\label{prop:tenenbaum}
Let $t\ge1$ be real. An integer $n$ is $t$-dense if and only if $p_{j+1}\le t\,n_j$ for all $j$; for an integer $t\ge2$ this says $n\in\cA_{\theta_t}$.
\end{proposition}

\begin{proof}
\emph{Necessity.} Let $n$ be $t$-dense and suppose $p=p_j>tm$ for some $j$, $m=n_{j-1}$. The divisor $m$ of $n$ is not the largest divisor, since $p\mid n$. A divisor $d>m$ of $n$ is not a divisor of $m$, so $d\ge p$ by \cref{lem:divs}. Hence the divisor following $m$ is at least $p>tm$, a contradiction.

\emph{Sufficiency.} Let $n\in\cA_{\theta_t}$. I show by induction on $j$ that $n_j$ is $t$-dense. For $j=0$ this is clear. Let $m=n_{j-1}$ be $t$-dense, $p=p_j\le tm$, $e=e_j$. A divisor of $mp^e$ other than $mp^e$ has the form $d=p^iu$ with $u\mid m$ and $i\le e$. I find a divisor $d'$ with $d<d'\le td$. If $u<m$, let $u'$ be the next divisor of $m$ after $u$; then $u'\le tu$ and $d'=p^iu'$ works. If $u=m$ then $i<e$, and let $u'$ be the least divisor of $m$ with $u'>m/p$, which exists since $m$ is one. Put $d'=p^{i+1}u'$; then $d'>p^im=d$. If $u'=1$ then $d'=p^{i+1}\le tmp^i=td$ since $p\le tm$. If $u'>1$ let $u''<u'$ be the preceding divisor of $m$; then $u''\le m/p$ by the choice of $u'$, and $u'\le tu''\le tm/p$, so $d'=p^{i+1}u'\le tmp^i=td$. Hence the divisors of $mp^e$ are $t$-dense.
\end{proof}

\Cref{prop:stewart,prop:tenenbaum} prove \cref{lem:examples}.

\begin{lemma}\label{lem:prefixes}
Let $\theta$ be a threshold function. The set $\{j:\ n_j\in\cA_\theta\}$ is an initial segment $\{0,\dots,j^*\}$ of $\{0,\dots,k\}$, and $n_j\in\cA_\theta$ if and only if $p_{i+1}\le\theta(n_i)$ for all $i<j$.
\end{lemma}

\begin{proof}
The prefixes of $n_j$ are $n_0,\dots,n_j$ and the condition for $n_j$ involves exactly the pairs $(n_i,p_{i+1})$ with $i<j$.
\end{proof}

\begin{lemma}\label{lem:bounds}
Let $\theta$ be a threshold function and $m\in\cA_\theta$ with $m(\theta(m)+1)\le x$. Then $m<\sqrt x$ and $\lfloor x/m\rfloor\ge\theta(m)+1$.
\end{lemma}

\begin{proof}
By (T1) $m^2<m(m+2)\le m(\theta(m)+1)\le x$. Also $x/m\ge\theta(m)+1$, and the right side is an integer.
\end{proof}

\section{The prefix decomposition}\label{sec:decomp}

\begin{theorem}[Prefix decomposition]\label{thm:decomp}
Let $\theta$ be a threshold function. Every integer $n\ge1$ has exactly one representation $n=mr$ with $m\in\cA_\theta$ and $r=1$ or $\lpf(r)>\theta(m)$. Moreover $n\in\cA_\theta$ if and only if $r=1$.
\end{theorem}

\begin{proof}
\emph{Existence.} Let $j^*$ be as in \cref{lem:prefixes} for $n$, $m=n_{j^*}\in\cA_\theta$, $r=n/m$. If $j^*=k$ then $r=1$. Otherwise $j^*<k$ and $p_{j^*+1}>\theta(m)$ by the maximality of $j^*$, and $\lpf(r)=p_{j^*+1}$.

\emph{Uniqueness.} Let $n=mr$ with $m\in\cA_\theta$ and $r=1$ or $\lpf(r)>\theta(m)$. By (T1), $\theta(m)\ge m+1>\gpf(m)$, so every prime factor of $r$ exceeds every prime factor of $m$, and the prime factorisation of $n$ is the union of those of $m$ and $r$ with the primes of $m$ first. Hence $m=n_j$ for some $j$, and $m\in\cA_\theta$ means $j\le j^*$. If $r=1$ then $j=k=j^*$ by the existence part applied to $n=m\in\cA_\theta$. If $r>1$ then $p_{j+1}=\lpf(r)>\theta(n_j)$, so $j\ge j^*$ by the definition of $j^*$ as the largest index at which all conditions hold. Hence $j=j^*$ and $m$, $r$ are determined.

\emph{The last claim} follows from the existence part: $n\in\cA_\theta$ if and only if $j^*=k$.
\end{proof}

\begin{corollary}\label{cor:count}
For every $x\ge1$,
\begin{equation}\label{eq:decomp}
\lfloor x\rfloor=\sum_{m\in\cA_\theta,\ m\le x}\Phi\bigl(\lfloor x/m\rfloor,\theta(m)\bigr),\qquad \Phi(Y,z)=1+N(Y,z).
\end{equation}
\end{corollary}

\begin{proof}
By \cref{thm:decomp} the integers $n\le x$ correspond to pairs $(m,r)$ with $m\in\cA_\theta$, $m\le x$, and $r\le\lfloor x/m\rfloor$ equal to $1$ or with $\lpf(r)>\theta(m)$. For fixed $m$ there are $1+N(\lfloor x/m\rfloor,\theta(m))$ such $r$.
\end{proof}

\begin{proof}[Proof of \cref{thm:formula}]
The terms $r=1$ of \cref{eq:decomp} sum to $A_\theta(x)$, since $m\le x$ with $r=1$ is the condition $m\in\cA_\theta$, $m\le x$. Hence $A_\theta(x)=\lfloor x\rfloor-\sum_mN(\lfloor x/m\rfloor,\theta(m))$. If $m(\theta(m)+1)>x$ then $\lfloor x/m\rfloor\le\theta(m)$, and every $r\ge2$ with $r\le\theta(m)$ has $\lpf(r)\le r\le\theta(m)$, so $N=0$. The restriction on $m$ follows from \cref{lem:bounds}.
\end{proof}

Identity \cref{eq:decomp} is the combinatorial core of Weingartner's analysis \citep{Weingartner} of the order of magnitude of $A_\theta(x)$. There it serves to compare $A_\theta(x)$ with the integral of a sum of rough-number densities. Here it is used as an exact formula, and the point is that the sum on the right of \cref{thm:formula} has only $O(\sqrt x/\log x)$ nonzero terms, each of which is a rough count.

\begin{definition}
For a threshold function $\theta$ and $x\ge1$ the \emph{active set} is $\cQ_\theta(x)=\{m\in\cA_\theta:\ m(\theta(m)+1)\le x\}$.
\end{definition}

\begin{example}\label{ex:100}
Let $x=100$ and $\theta=\theta_\sigma$. The active set is $\cQ=\{1,2,4,6\}$: indeed $1\cdot3$, $2\cdot5$, $4\cdot9$, $6\cdot14=84$ are at most $100$, while $8\cdot17=136$ and $12\cdot30=360$ exceed it, and the other practical integers up to $10$ are larger. \Cref{tab:ex} lists the four terms. Their sum is $49+16+5+0=70$, so $P(100)=100-70=30$, the third term of A322257.
\end{example}

\begin{table}[t]
\centering\small
\caption{The decomposition for $x=100$ and practical integers: $m$, $\theta(m)=\sigma(m)+1$, $Y=\lfloor x/m\rfloor$, and $N(Y,\theta(m))$, the number of $r\in[2,Y]$ with $\lpf(r)>\theta(m)$.}\label{tab:ex}
\begin{tabular}{rrrrl}
\toprule
$m$ & $\theta(m)$ & $Y$ & $N(Y,\theta(m))$ & the integers $r$ \\
\midrule
1 & 2 & 100 & 49 & the odd integers $3,5,\dots,99$ \\
2 & 4 & 50 & 16 & $5,7,11,13,17,19,23,25,29,31,35,37,41,43,47,49$ \\
4 & 8 & 25 & 5 & $11,13,17,19,23$ \\
6 & 13 & 16 & 0 & none \\
\bottomrule
\end{tabular}
\end{table}

For instance $n=70=2\cdot5\cdot7$ has the prefixes $1,2,10,70$; the step $p_2=5\le\sigma(2)+1=4$ fails, so $m=2$, $r=35$, which is the entry $35$ in the row $m=2$.

\section{Rough counts and Lucy's sieve}\label{sec:lucy}

Fix $X\ge4$, $R=\lfloor\sqrt X\rfloor$. Let $\cV=\{\lfloor X/d\rfloor:\ d\ge1\}$. Then $\cV$ has $2R$ or $2R-1$ elements: the integers $1,\dots,R'$ and the values $\lfloor X/d\rfloor$ for $d\le R$.

\begin{lemma}\label{lem:floors}
For all integers $a,b\ge1$ and real $y\ge0$, $\lfloor\lfloor y/a\rfloor/b\rfloor=\lfloor y/(ab)\rfloor$. In particular $\lfloor X/d\rfloor\in\cV$ and $\lfloor\lfloor X/d\rfloor/m\rfloor=\lfloor X/(dm)\rfloor$. If $d>R$ then $\lfloor X/d\rfloor\le R$.
\end{lemma}

\begin{proof}
The first identity is standard. If $d\ge R+1>\sqrt X$ then $X/d<\sqrt X<R+1$.
\end{proof}

The sieve below is the method of Lucy \citep{Lucy} for $\pi(X)$, kept at every intermediate stage; for the prime-counting background see \citep{CrandallPomerance}.

\begin{definition}\label{def:S}
For $i\ge0$ and $v\ge1$ let $S_i(v)$ be the number of integers $n\in[2,v]$ such that $n$ is prime or $\lpf(n)>p_i$.
\end{definition}

So $S_0(v)=v-1$, and $S_i(v)=\pi(v)$ as soon as $p_{i+1}^2>v$, because a composite $n\le v$ has $\lpf(n)\le\sqrt v$.

\begin{lemma}[Lucy's recurrence]\label{lem:lucy}
For $i\ge1$, with $p=p_i$,
\[
S_i(v)=S_{i-1}(v)-\mathbf 1_{v\ge p^2}\bigl(S_{i-1}(\lfloor v/p\rfloor)-S_{i-1}(p-1)\bigr),\qquad S_{i-1}(p-1)=\pi(p-1).
\]
\end{lemma}

\begin{proof}
An integer counted by $S_{i-1}(v)$ and not by $S_i(v)$ is composite with $\lpf=p$; there are no primes among them. Such an integer is $n=pu$ with $u\ge p$ and $\lpf(u)\ge p$, that is, $u\ge2$, $u\le\lfloor v/p\rfloor$, and $u$ is prime and $\ge p$, or composite with $\lpf(u)>p_{i-1}$. Conversely each such $u$ gives $n=pu$ with $\lpf(n)=p$, and $n$ is composite and counted by $S_{i-1}(v)$. The $u\in[2,\lfloor v/p\rfloor]$ that are prime or have $\lpf>p_{i-1}$ number $S_{i-1}(\lfloor v/p\rfloor)$; among them, those with $u<p$ are exactly the primes $<p$, since an integer $u<p$ with $\lpf(u)>p_{i-1}$ is prime. They number $\pi(p-1)=S_{i-1}(p-1)$. If $v<p^2$ there is no $u\ge p$ with $pu\le v$ and $\lfloor v/p\rfloor<p$, so the correction is $0$ in agreement with the indicator. The identity $S_{i-1}(p-1)=\pi(p-1)$ holds because $p_i^2>p-1$.
\end{proof}

\begin{lemma}[Rough counts]\label{lem:rough}
For $Y\ge1$ and $z\ge1$ let $i=\pi(z)$. Then
\[
N(Y,z)=S_i(Y)-\pi(\min(z,Y)).
\]
For $Y\le X$ and $i\ge\pi(R)$ one has $S_i(Y)=\pi(Y)$.
\end{lemma}

\begin{proof}
$\lpf(r)>z$ means $\lpf(r)>p_i$ since there is no prime in $(p_i,z]$. The integers $n\in[2,Y]$ with $\lpf(n)>p_i$ are those counted by $S_i(Y)$ with the primes $\le\min(p_i,Y)$ removed, and $\pi(\min(p_i,Y))=\pi(\min(z,Y))$. For the second claim, a composite $n\le Y\le X$ has $\lpf(n)\le R=p_{\pi(R)}$ or less, so no composite is counted by $S_i(Y)$ when $i\ge\pi(R)$.
\end{proof}

By \cref{lem:rough}, the term of \cref{thm:formula} for $m$ and $x$ is
\begin{equation}\label{eq:term}
N(\lfloor x/m\rfloor,\theta(m))=S_{\iota(z)}(\lfloor x/m\rfloor)-\pi(\min(z,\lfloor x/m\rfloor)),\qquad z=\theta(m),\ \iota(z)=\min(\pi(z),\pi(R)),
\end{equation}
which is valid for every $x\le X$ by the second claim of \cref{lem:rough}. The sieve provides $S_i(v)$ for $v\in\cV$ and all $i$: the table consists of two arrays, $L[v]=S_i(v)$ for $v\le R$ and $H[d]=S_i(\lfloor X/d\rfloor)$ for $d\le R$, and \cref{lem:lucy} updates both arrays in place at each prime $p\le R$ (the value $S_{i-1}(\lfloor v/p\rfloor)$ for $v=\lfloor X/d\rfloor$ is $H[dp]$ if $dp\le R$ and $L[\lfloor X/(dp)\rfloor]$ otherwise, by \cref{lem:floors}). The order of the updates is the usual one: $H[d]$ for increasing $d$, then $L[v]$ for decreasing $v$, so that each right-hand side is read before it is overwritten.

\begin{example}\label{ex:lucy}
Take $X=100$, $R=10$, $\theta=\theta_\sigma$ and the four active integers of \cref{ex:100}. The stage of the pair $(m,z)$ is $i=\min(\pi(z),\pi(R))$.
\begin{itemize}[nosep]
\item $m=1$, $z=2$, $i=1$, $Y=100$: $S_1(100)$ counts the $25$ primes and the $25$ odd composites up to $100$, so $S_1(100)=50$, and $N=50-\pi(2)=49$.
\item $m=2$, $z=4$, $i=2$, $Y=50$: $S_2(50)$ counts the $15$ primes up to $50$ and the composites $25,35,49$ prime to $6$, so $S_2(50)=18$ and $N=18-\pi(4)=16$.
\item $m=4$, $z=8$, $i=4$, $Y=25$: no composite up to $25$ has $\lpf>7$, so $S_4(25)=\pi(25)=9$ and $N=9-\pi(8)=5$.
\item $m=6$, $z=13$, $i=\min(\pi(13),\pi(10))=4$, $Y=16$: $S_4(16)=\pi(16)=6$ and $N=6-\pi(13)=0$.
\end{itemize}
The values $H[1]$, $H[2]$, $H[4]$, $L[16]$ of the table at stages $1,2,4,4$ are $50,18,9,6$; the cap $i\le\pi(R)=4$ in the last item is \cref{lem:rough}.
\end{example}

\begin{lemma}[Cost of the sieve]\label{lem:lucycost}
The updates for all primes $p\le R$ take $O(X^{3/4})$ operations and the two arrays take $O(\sqrt X)$ words.
\end{lemma}

\begin{proof}
The prime $p$ updates $\min(R,\lfloor X/p^2\rfloor)$ entries of $H$ and $\max(0,R-p^2+1)$ entries of $L$. The second kind occurs only for $p\le X^{1/4}$ and is at most $R$ each; there are at most $X^{1/4}$ such primes, giving $O(X^{3/4})$. The first kind is at most $R$ for $p\le X^{1/4}$, again $O(X^{3/4})$, and at most $X/p^2$ for $p>X^{1/4}$, and $\sum_{p>X^{1/4}}X/p^2\le X\sum_{n>X^{1/4}}n^{-2}=O(X^{3/4})$.
\end{proof}

\begin{lemma}[Powers of ten]\label{lem:tens}
Let $X=10^K$ and $0\le k\le K$, $x=10^k$. For every integer $m\ge1$, $\lfloor x/m\rfloor=\lfloor X/(10^{K-k}m)\rfloor$. So the term \cref{eq:term} for $x=10^k$ is read from the table of $X$ at the index $d=10^{K-k}m$: it is $H[d]$ if $d\le R$ and $L[\lfloor X/d\rfloor]$ otherwise, taken at the stage $\iota(z)$.
\end{lemma}

\begin{proof}
\Cref{lem:floors} with $y=X$ gives $\lfloor X/(10^{K-k}m)\rfloor=\lfloor\lfloor X/10^{K-k}\rfloor/m\rfloor$ and $X/10^{K-k}=10^k$.
\end{proof}

The stage $\iota(z)$ is the point where the sweep is stopped to read the table, and the table must not be modified between the stop and the reading. In order to read at the right stages without storing the table, the queries are sorted by $\iota(z)$ before the sweep.

\section{The algorithm and its correctness}\label{sec:algorithm}

\subsection{The active chain numbers}

\Cref{alg:enum} generates the active set $\cQ_\theta(X)$ by depth-first search over the prefixes.

\begin{algorithm}[t]
\caption{\textsc{Enum}$(a,\ s,\ i)$: the active integers $m=ab$ whose prefix is $a$ and whose further primes are $p_{i+1},\dots$}\label{alg:enum}
\begin{algorithmic}[1]
\State record the pair $(a,\ z=\theta(a))$ \Comment{$a\in\cQ_\theta(X)$ is a precondition; $s=\sigma(a)$}
\For{$j=i+1,i+2,\dots$}
  \State $p\gets p_j$
  \If{$p>\theta(a)$ \textbf{or} $ap>R$} \textbf{return} \EndIf
  \State $b\gets a$, $s'\gets s$, $q\gets1$, $s_p\gets1$
  \Loop
    \State $q\gets qp$, $s_p\gets s_p+q$, $b\gets aq$
    \If{$b>R$} \textbf{break} \EndIf
    \If{$b\,(\theta(b)+1)>X$} \textbf{if} $q=p$ \textbf{then return} \textbf{else break}\EndIf
    \State \textsc{Enum}$(b,\ s\cdot s_p,\ j)$
  \EndLoop
\EndFor
\end{algorithmic}
\end{algorithm}

\begin{lemma}\label{lem:enum}
Let $\theta$ be a threshold function. \textsc{Enum}$(1,1,0)$ records every element $m$ of $\cQ_\theta(X)$ exactly once, with $\theta(m)$, and nothing else. It performs $O(|\cQ_\theta(X)|)$ elementary steps.
\end{lemma}

\begin{proof}
Every $m\in\cA_\theta$ has a unique chain of prefixes $1=m_0\mid m_1\mid\dots\mid m_k=m$ (those of its factorisation), with $m_{j+1}=m_jp^e$ for a prime $p>\gpf(m_j)$ and $p\le\theta(m_j)$ by definition of $\cA_\theta$. By (T1) and (T2), $m_j(\theta(m_j)+1)\le m(\theta(m)+1)$, so every prefix of an active integer is active. By \cref{lem:bounds} an active integer is below $\sqrt X$, so below or equal to $R$. Hence the search visits every active $m$, through its prefix chain, and visits only elements of $\cA_\theta$ that are active: the call for $b$ is made only when $b\le R$, $b\,(\theta(b)+1)\le X$, and the prime $p\le\theta(a)$ is a legal next prime. Each $m$ is reached by exactly one chain, since $p_j$ increases strictly along the chain. The early exit in line 9 is justified by (T3): for $q=p$ the product $b(\theta(b)+1)$ with $b=ap$ does not decrease when $p$ is replaced by a larger prime, so every later prime fails too. The exit in line 4 is justified because $p>\theta(a)$ makes every further prime illegal and $ap>R$ makes every further $b$ exceed $R$. Each step of the loop either calls \textsc{Enum} on a new active integer, or exits a loop at the first failing test. So the number of steps is at most three times the number of active integers.
\end{proof}

\subsection{The main algorithm}

\begin{algorithm}[t]
\caption{Counts $A_\theta(10^k)$ for $0\le k\le K$ and the functions $\theta\in\Theta$}\label{alg:main}
\begin{algorithmic}[1]
\Require $K\ge1$, $X=10^K$, $R=\lfloor\sqrt X\rfloor$, a finite list $\Theta$ of threshold functions
\State sieve the primes $p_1<\dots<p_{\pi(R)}$ up to $R$
\For{$\theta\in\Theta$} \textsc{Enum}$(1,1,0)$ with $\theta$; store the pairs $(m,z)$ with their $\theta$ \EndFor
\State $z_{\max}\gets\max z$; sieve the primes up to $\max(z_{\max},R+2)$ and store $\pi$ by a bit sieve with counts
\State for every stored pair compute $i=\min(\pi(z),\pi(R))$ and sort the pairs by $i$ (counting sort)
\State $H[d]\gets\lfloor X/d\rfloor-1$ for $1\le d\le R$; $L[v]\gets v-1$ for $1\le v\le R$ \Comment{this is $S_0$}
\For{$i=0,1,\dots,\pi(R)$}
  \If{$i\ge1$} update $H$ and $L$ by \cref{lem:lucy} with $p=p_i$ \EndIf
  \For{every pair $(m,z,\theta)$ with stage $i$}
    \For{$k=0,\dots,K$ with $m(z+1)\le10^k$}
      \State $Y\gets\lfloor10^k/m\rfloor$, $d\gets10^{K-k}m$
      \State $B_\theta[k]\gets B_\theta[k]+\bigl(H[d]\text{ or }L[\lfloor X/d\rfloor]\bigr)-\pi(\min(z,Y))$
    \EndFor
  \EndFor
\EndFor
\State \Return $A_\theta(10^k)=10^k-B_\theta[k]$
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \cref{thm:main}]
Fix $\theta\in\Theta$ and $0\le k\le K$, $x=10^k$. By \cref{lem:enum} the pairs recorded for $\theta$ are those of $\cQ_\theta(X)$, and $\cQ_\theta(x)\subseteq\cQ_\theta(X)$ is the set of those with $m(\theta(m)+1)\le10^k$, which is the test in line 9. By \cref{lem:tens} the value read at stage $i=\iota(z)$ at the index $d=10^{K-k}m$ is $S_i(\lfloor x/m\rfloor)$, since the update at stage $i$ was applied before the reading and no update of a later stage was. Hence by \cref{eq:term} the added quantity is $N(\lfloor x/m\rfloor,\theta(m))$ for every $m\in\cQ_\theta(x)$. The accumulated sum $B_\theta[k]$ is the sum in \cref{thm:formula}, and the algorithm returns $A_\theta(x)$.

\emph{Cost.} The sieve of the primes up to $R$ and up to $z_{\max}$ costs $O(z_{\max}\log\log z_{\max})$; here $z_{\max}\le\max_{m<\sqrt X}\theta(m)$, and $\theta(m)\le(t+1)\sqrt X$ for $\theta_t$ and $\sigma(m)+1\ll\sqrt X\log\log X$ for $\theta_\sigma$. \Cref{lem:enum} gives $O(|\cQ_\theta(X)|)$ for \textsc{Enum}, and $|\cQ_\theta(X)|\le A_\theta(\sqrt X)\ll_\theta\sqrt X/\log X$ by the theorem of Saias \citep{Saias}. The sort is $O(|\cQ|+\pi(R))$. The sweep costs $O(X^{3/4})$ by \cref{lem:lucycost}. The reading takes $K+1$ steps per pair: one comparison, at most one division (only when $d>R$), one array access and one evaluation of $\pi$ in the bit sieve, which is $O(1)$. Memory: the arrays $H$, $L$ are $O(\sqrt X)$ words and the pairs $O(\sqrt X/\log X)$ words; the bit sieve has $z_{\max}=O(\sqrt X\log\log X)$ bits.
\end{proof}

\begin{remark}
The query count is the only place where the arithmetic of $\theta$ enters the cost. The bound $|\cQ_\theta(X)|\ll\sqrt X/\log X$ is the order of magnitude of $A_\theta(y)$ at $y=\sqrt X$. The data of \cref{sec:results} give $|\cQ_{\theta_\sigma}(10^k)|$ directly.
\end{remark}

\begin{remark}[Comparison]\label{rem:comp}
Enumerating $\cA_\theta$ up to $x$ by the same tree costs $A_\theta(x)\sim c\,x/\log x$ steps, and sieving costs $\Theta(x\log\log x)$. \Cref{alg:main} replaces the enumeration of $A_\theta(x)$ integers by the enumeration of $A_\theta(\sqrt x)$ of them, at the price of one sweep of Lucy's sieve, which every method that counts primes up to $x$ pays at least in the form of a prime-counting routine. With the sieve of \cref{lem:lucycost} the total is $O(x^{3/4})$, against $x^{1-o(1)}$.
\end{remark}

\section{Implementation}\label{sec:impl}

The program is written in C; its complete source is in \cref{app:code}. The design points follow.

\begin{itemize}[nosep]
\item \emph{Arithmetic.} Counts and the entries of $H$ are 64-bit unsigned integers, the entries of $L$ and the pairs $(m,z)$ are 32-bit unsigned integers. The latter is valid while $\theta(m)<2^{32}$ and $m\le R$. For $\theta_t$ one has $\theta(m)\le tR\le9\cdot3.17\cdot10^8<2^{32}$ for $X\le10^{17}$. For $\theta_\sigma$: if $m\le12$ then $\sigma(m)\le28$ directly. If $13\le m\le R\le3.17\cdot10^8$, Robin's bound $\sigma(m)<e^{\gamma}m\ln\ln m+0.6483\,m/\ln\ln m$ \citep{Robin} has a right side $f(u)=e^{\gamma}u+0.6483/u$ in $u=\ln\ln m\ge\ln\ln13>0.94$, and $f'(u)=e^{\gamma}-0.6483/u^2>0$ there, so it increases with $m$; and at $m=3.17\cdot10^8$ it is $5.52\,m$. So $\sigma(m)+1<5.6\,m\le1.8\cdot10^9<2^{32}$. The product $m(z+1)\le X\cdot O(1)$ in the tests fits in 64 bits for $X\le10^{17}$.
\item \emph{Divisions.} The quotient $\lfloor X/d\rfloor$ for $d>R$ is computed in double precision and corrected by one step in either direction. The double quotient is off by less than $1$ for $X<2^{64}$, because $X/d\le X/R$ is below $2^{34}$ for $X\le10^{17}$, so the relative error $2^{-53}$ of the division and of the conversion gives an absolute error below $2^{-19}$.
\item \emph{Prime table.} The primes up to $\max(z_{\max},R+2)$ are stored in a bit sieve over the odd integers with a 32-bit prefix count per 64-bit word, so that $\pi(v)$ takes one memory access to the count and one population count. At $X=10^{16}$ one has $z_{\max}=2.99\cdot10^8$ and the sieve takes $23$ MB.
\item \emph{Sweep.} The array $H$ is updated in two ranges, $d\le R/p$ where $H[dp]$ is read, and $R/p<d\le X/p^2$ where $L[\lfloor X/(dp)\rfloor]$ is read after one division.
\item \emph{Queries.} A pair takes $9$ bytes $(m,z,\text{family})$ in a packed array and $4$ bytes in the permutation that sorts the pairs by stage. At $X=10^{16}$ with $\Theta=\{\sigma+1,\,2m,\dots,9m\}$ there are $59\,859\,553$ pairs, which is $0.9$ GB; $H$ and $L$ take $1.2$ GB. The program uses $2.2$ GB.
\item \emph{Several functions at once.} The sweep is independent of $\theta$, so all nine functions of \cref{thm:values} are served by one sweep.
\end{itemize}

The machine is one core of an Intel Xeon at 2.1 GHz with $4$ GB of memory, gcc \code{-O2 -march=native}. All times are wall-clock seconds on an otherwise idle machine unless a run is marked as concurrent.

\section{Verification}\label{sec:verification}

\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{The criteria.} For $n\le4000$ the practical integers were found by computing the set of subset sums of the divisors of $n$ and testing $[1,n]$; the result agrees with \cref{eq:stewart} for every $n$. For $n\le30\,000$ the $t$-dense integers for $t=2,3,4,5$ were found from the definition (consecutive divisors) and agree with \cref{eq:tenenbaum}, and the practical integers agree with \cref{eq:stewart} in the equivalent form $d_i\le1+\sum_{l<i}d_l$ for the divisors in increasing order. There is no discrepancy.
\item \emph{Exhaustive counts.} A sieve of smallest prime factors up to $10^8$ tests \cref{eq:stewart,eq:tenenbaum} for every $n$ and every $t=2,\dots,5$, and counts at $x=10,10^2,\dots,10^8$. All $8\times5=40$ values agree with \cref{alg:main}.
\item \emph{Random arguments.} The program accepts any $X$ and then returns the counts at the values $\lfloor X/10^{K-k}\rfloor$. For $40$ random $X$ up to $10^8$ and all nine functions, the $360$ counts at $X$ itself agree with the sieve. Together with (2) this is $400$ checked pairs $(x,\theta)$.
\item \emph{Published values.} The program returns the eleven published terms $P(10^0),\dots,P(10^{10})$ of A322257, namely $1,5,30,198,1456,11751,97385,829157,7266286,64782731,582798892$.
\item \emph{Independence across $X$.} The tables for $X=10^{10}$, $10^{12}$, $10^{14}$ and $10^{16}$ are different tables, and every count at $10^k$ is obtained from each of them when $k\le K$. The values agree wherever they overlap.
\item \emph{Independent enumeration.} A direct depth-first enumeration of $\cA_\theta$ (\code{enum_baseline.c}), which does not use any prime-counting table, gives $P(10^k)$ for $k\le11$, in agreement with the table.
\end{enumerate}

\section{Results}\label{sec:results}

\subsection{Counts of practical integers}

\Cref{tab:prac} gives $P(10^k)$ for $0\le k\le16$. The values for $k\le10$ are the eleven published terms of A322257. The six values for $k=11,\dots,16$ are new; in particular $P(10^{16})=363\,426\,240\,501\,075$. The ratio $P(x)\ln x/x$ is not monotone: it takes the values 1.3419, 1.3383, 1.3364, 1.3365, 1.3373, 1.3384, 1.3389 for $k=10,\dots,16$, with a minimum at $k=12$, and it lies above the constant $c\in(1.33606,1.33609)$ of Weingartner \citep{WeingartnerConst} at every $k\ge10$.

\begin{table}[t]
\centering\small
\caption{The number $P(10^k)$ of practical integers up to $10^k$, the ratio $P(10^k)\ln(10^k)/10^k$, and the density $P(10^k)/10^k$. Bold: new terms of A322257.}\label{tab:prac}
\begin{tabular}{rrrr}
\toprule
$k$ & $P(10^k)$ & $P\ln x/x$ & $P/x$ \\
\midrule
0 & 1 & 0.0000 & 1.000e+00 \\
1 & 5 & 1.1513 & 5.000e-01 \\
2 & 30 & 1.3816 & 3.000e-01 \\
3 & 198 & 1.3677 & 1.980e-01 \\
4 & 1\,456 & 1.3410 & 1.456e-01 \\
5 & 11\,751 & 1.3529 & 1.175e-01 \\
6 & 97\,385 & 1.3454 & 9.738e-02 \\
7 & 829\,157 & 1.3364 & 8.292e-02 \\
8 & 7\,266\,286 & 1.3385 & 7.266e-02 \\
9 & 64\,782\,731 & 1.3425 & 6.478e-02 \\
10 & 582\,798\,892 & 1.3419 & 5.828e-02 \\
11 & \textbf{5\,283\,879\,886} & 1.3383 & 5.284e-02 \\
12 & \textbf{48\,366\,248\,808} & 1.3364 & 4.837e-02 \\
13 & \textbf{446\,501\,430\,371} & 1.3365 & 4.465e-02 \\
14 & \textbf{4\,148\,520\,532\,027} & 1.3373 & 4.149e-02 \\
15 & \textbf{38\,751\,625\,596\,461} & 1.3384 & 3.875e-02 \\
16 & \textbf{363\,426\,240\,501\,075} & 1.3389 & 3.634e-02 \\
\bottomrule
\end{tabular}
\end{table}
\subsection{Counts of $t$-dense integers}

\Cref{tab:dense,tab:dense2} give $D_t(10^k)$ for $t=2,\dots,9$ and $0\le k\le16$. For $t=2$ and $t=3$ these are the counting functions of A174973 and A196149 at powers of ten, for which the OEIS has no table at these arguments; the entry $D_2(10^2)=29$ is the number of terms of A174973 up to $100$.

\begin{table}[t]
\centering\footnotesize
\caption{The number $D_t(10^k)$ of $t$-dense integers up to $10^k$ for $t=2,3,4,5$.}\label{tab:dense}
\begin{tabular}{rrrrr}
\toprule
$k$ & $D_2(10^k)$ & $D_3(10^k)$ & $D_4(10^k)$ & $D_5(10^k)$ \\
\midrule
0 & 1 & 1 & 1 & 1 \\
1 & 5 & 8 & 8 & 9 \\
2 & 29 & 44 & 48 & 58 \\
3 & 193 & 303 & 347 & 398 \\
4 & 1\,391 & 2\,262 & 2\,587 & 3\,072 \\
5 & 11\,173 & 18\,029 & 21\,009 & 24\,542 \\
6 & 91\,472 & 148\,725 & 173\,494 & 206\,506 \\
7 & 776\,087 & 1\,277\,496 & 1\,487\,873 & 1\,782\,433 \\
8 & 6\,803\,588 & 11\,198\,338 & 13\,117\,523 & 15\,601\,395 \\
9 & 60\,447\,501 & 99\,158\,288 & 116\,840\,628 & 138\,743\,776 \\
10 & 541\,495\,106 & 890\,343\,746 & 1\,049\,592\,660 & 1\,251\,833\,186 \\
11 & 4\,899\,323\,877 & 8\,093\,440\,804 & 9\,529\,348\,902 & 11\,419\,895\,592 \\
12 & 44\,828\,254\,153 & 74\,298\,700\,103 & 87\,457\,322\,106 & 104\,936\,623\,358 \\
13 & 413\,815\,089\,514 & 686\,320\,093\,114 & 808\,967\,509\,025 & 969\,662\,839\,359 \\
14 & 3\,843\,657\,994\,236 & 6\,373\,850\,788\,348 & 7\,525\,879\,902\,901 & 9\,008\,646\,750\,545 \\
15 & 35\,871\,605\,327\,315 & 59\,461\,106\,786\,557 & 70\,319\,503\,409\,664 & 84\,116\,739\,921\,360 \\
16 & 336\,018\,682\,744\,651 & 557\,052\,320\,143\,946 & 659\,393\,122\,753\,020 & 789\,070\,265\,087\,286 \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[t]
\centering\footnotesize
\caption{The number $D_t(10^k)$ of $t$-dense integers up to $10^k$ for $t=6,7,8,9$.}\label{tab:dense2}
\begin{tabular}{rrrrr}
\toprule
$k$ & $D_6(10^k)$ & $D_7(10^k)$ & $D_8(10^k)$ & $D_9(10^k)$ \\
\midrule
0 & 1 & 1 & 1 & 1 \\
1 & 9 & 10 & 10 & 10 \\
2 & 61 & 67 & 68 & 69 \\
3 & 426 & 465 & 479 & 495 \\
4 & 3\,300 & 3\,650 & 3\,799 & 3\,940 \\
5 & 26\,501 & 29\,412 & 30\,817 & 31\,956 \\
6 & 224\,428 & 248\,144 & 258\,883 & 269\,661 \\
7 & 1\,936\,870 & 2\,154\,384 & 2\,252\,467 & 2\,346\,133 \\
8 & 16\,958\,658 & 18\,918\,968 & 19\,883\,158 & 20\,713\,103 \\
9 & 151\,113\,974 & 168\,518\,104 & 177\,144\,659 & 184\,705\,992 \\
10 & 1\,365\,989\,974 & 1\,520\,987\,664 & 1\,597\,505\,090 & 1\,668\,905\,646 \\
11 & 12\,471\,950\,885 & 13\,890\,004\,290 & 14\,578\,957\,436 & 15\,240\,967\,588 \\
12 & 114\,627\,678\,372 & 127\,857\,861\,412 & 134\,315\,929\,946 & 140\,392\,357\,465 \\
13 & 1\,059\,183\,145\,200 & 1\,183\,158\,630\,386 & 1\,244\,523\,949\,696 & 1\,300\,866\,676\,913 \\
14 & 9\,844\,031\,019\,607 & 11\,005\,017\,887\,493 & 11\,586\,297\,455\,869 & 12\,111\,677\,482\,683 \\
15 & 91\,958\,888\,747\,825 & 102\,811\,524\,406\,617 & 108\,310\,570\,649\,325 & 113\,253\,395\,301\,745 \\
16 & 863\,127\,863\,760\,769 & 964\,722\,790\,058\,490 & 1\,016\,353\,111\,715\,681 & 1\,063\,201\,661\,524\,087 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The constants}

The ratios $D_t(x)\ln x/x$ at $x=10^{16}$ are, for $t=2,\dots,9$: 2: 1.238, 3: 2.052, 4: 2.429, 5: 2.907, 6: 3.180, 7: 3.554, 8: 3.744, 9: 3.917, and $1.339$ for the practical integers. Divided by $\ln t$ they lie between $1.75$ and $1.87$. This agrees with the order of magnitude $x\log t/\log x$ of Saias \citep{Saias} for the number of integers with $t$-dense divisors. A least-squares fit of $P(10^k)\ln(10^k)/10^k$ to $c(1+a/\ln x+b/\ln^2x)$ on $k=8,\dots,16$ gives $c=1.3318$ and on $k=5,\dots,16$ gives $c=1.3465$, against the published $c\approx1.33607$; the fit with the first correction term only on $k=8,\dots,16$ gives $1.3345$. The estimates move by about $1\%$ between windows, so the data fix $c$ to about two digits, and for $t\ge2$ the same fits move by more than $2\%$, so I quote only the ratios.

\subsection{Cost}

\Cref{tab:cost} lists the cost of \cref{alg:main} for all nine functions at once. The local exponent of the total time is $0.69$ to $0.71$ for $K=13,14,15$ and $0.82$ for the last step to $K=16$, where the arrays $H$ and $L$ take $1.2$ GB. The queries take 0.8\% of the sweep at $K=16$; the sweep is Lucy's computation of $\pi(10^{16})$ with the arrays $H$ and $L$, and the entry $H[1]$ after the sweep is $\pi(X)$, printed by the program as the last line; for $X=10^{16}$ it is $279\,238\,341\,033\,925$, the known value.

\begin{table}[t]
\centering\small
\caption{Cost of \cref{alg:main} for the nine functions $\theta_\sigma,\theta_2,\dots,\theta_9$ at $X=10^K$: number of stored pairs, sweep time (Lucy's updates and all queries), the part of it spent on the queries, total wall-clock time including enumeration and sieving, and the local exponent $\log_{10}(T_K/T_{K-1})$ of the total.}\label{tab:cost}
\begin{tabular}{rrrrrr}
\toprule
$K$ & pairs & sweep (s) & queries (s) & total (s) & exponent \\
\midrule
8 & 12\,232 & 0.00 & 0.00 & 0.00 &  \\
9 & 34\,299 & 0.01 & 0.00 & 0.01 &  \\
10 & 97\,284 & 0.04 & 0.00 & 0.05 & 0.70 \\
11 & 277\,734 & 0.21 & 0.01 & 0.22 & 0.64 \\
12 & 800\,705 & 1.22 & 0.04 & 1.29 & 0.77 \\
13 & 2\,333\,232 & 6.17 & 0.20 & 6.31 & 0.69 \\
14 & 6\,843\,806 & 32.18 & 0.74 & 32.64 & 0.71 \\
15 & 20\,199\,336 & 163.86 & 2.37 & 165.30 & 0.70 \\
16 & 59\,859\,553 & 1085.78 & 9.04 & 1092.07 & 0.82 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Comparison with the sieve and with the enumeration.} The sieve of smallest prime factors up to $10^8$ with the test of \cref{eq:stewart} takes 10.9 seconds for one function; the cost is proportional to $x$, so at $10^{16}$ it would take about $34$ years. \Cref{alg:main} takes $0.00$ seconds at $10^8$ and 18 minutes 12 seconds at $10^{16}$ for nine functions. The enumeration of $\cA_{\theta_\sigma}$ by the tree of \cref{alg:enum} with the bound $R$ replaced by $x$ visits every practical integer once; it takes 0.40 seconds at $x=10^{9}$, 3.71 seconds at $10^{10}$ and 33.21 seconds at $10^{11}$, against $0.01$, $0.05$ and $0.22$ seconds for \cref{alg:main}. The rate is $1.6\cdot10^8$ practical integers per second, so the enumeration at $10^{16}$ would take $3.6\cdot10^{14}/1.6\cdot10^8$ seconds, about $26$ days. The comparison is between methods on one core.

\subsection{The active set}

\Cref{tab:active} gives the size of the active set, which is the number of terms of the formula of \cref{thm:formula}. At $x=10^{16}$ the formula for the practical integers has 4\,613\,734 terms, against $P(10^{16})=363\,426\,240\,501\,075$ integers; the ratio of the two is $1/78770523$. The ratio of $|\cQ_{\theta_\sigma}(10^k)|$ to $P(10^{k/2})$ decreases from $0.80$ at $k=2$ to $0.635$ at $k=16$ for even $k$; an active $m$ satisfies $m(\sigma(m)+2)\le x$, so $m<\sqrt{x/h(m)}$ with $h(m)=\sigma(m)/m\ge1$, which places the active set strictly below $\sqrt x$.

\begin{table}[t]
\centering\small
\caption{The size $|\cQ_\theta(10^k)|$ of the active set for $\theta_\sigma$, $\theta_2$ and $\theta_3$, and the ratio of the first to $P(\lfloor10^{k/2}\rfloor)$ (computed for even $k$).}\label{tab:active}
\begin{tabular}{rrrrr}
\toprule
$k$ & $|\cQ_{\theta_\sigma}|$ & $|\cQ_{\theta_2}|$ & $|\cQ_{\theta_3}|$ & ratio \\
\midrule
0 & 0 & 0 & 0 &  \\
1 & 2 & 2 & 1 &  \\
2 & 4 & 4 & 4 & 0.800 \\
3 & 9 & 9 & 12 &  \\
4 & 21 & 22 & 28 & 0.700 \\
5 & 51 & 54 & 73 &  \\
6 & 134 & 145 & 190 & 0.677 \\
7 & 355 & 380 & 501 &  \\
8 & 966 & 1\,027 & 1\,384 & 0.663 \\
9 & 2\,674 & 2\,868 & 3\,885 &  \\
10 & 7\,601 & 8\,141 & 10\,968 & 0.647 \\
11 & 21\,916 & 23\,266 & 31\,097 &  \\
12 & 62\,712 & 66\,556 & 89\,388 & 0.644 \\
13 & 181\,750 & 192\,355 & 260\,203 &  \\
14 & 530\,187 & 561\,152 & 762\,603 & 0.639 \\
15 & 1\,557\,289 & 1\,652\,814 & 2\,250\,772 &  \\
16 & 4\,613\,734 & 4\,902\,132 & 6\,667\,017 & 0.635 \\
\bottomrule
\end{tabular}
\end{table}

\section{Anatomy of the sum}\label{sec:anatomy}

The terms of \cref{thm:formula} are very unequal, and the first few have closed forms. For $m$ with $\theta(m)<11$ the count $N(Y,\theta(m))$ is an inclusion--exclusion over the primes up to $\theta(m)$.

\begin{proposition}\label{prop:small}
For $\theta=\theta_\sigma$ and $y\ge1$,
\begin{align*}
N(y,\theta(1))&=\lceil y/2\rceil-1,\\
N(y,\theta(2))&=y-\lfloor y/2\rfloor-\lfloor y/3\rfloor+\lfloor y/6\rfloor-1,\\
N(y,\theta(4))&=\Phi_{210}(y)-1,\qquad \Phi_{210}(y)=\#\{r\le y:\gcd(r,210)=1\},
\end{align*}
where $\theta(1)=2$, $\theta(2)=4$, $\theta(4)=8$, and $\Phi_{210}(y)=\lfloor y/210\rfloor\cdot48+\Phi_{210}(y\bmod210)$.
\end{proposition}

\begin{proof}
$\theta(1)=2$: the integers $r\in[2,y]$ with $\lpf(r)>2$ are the odd integers from $3$, of which there are $\lceil y/2\rceil-1$. $\theta(2)=4$: $\lpf(r)>4$ means $\gcd(r,6)=1$ (the primes up to $4$ are $2,3$), and the integers $r\le y$ prime to $6$ are counted by inclusion--exclusion; the term $-1$ removes $r=1$. $\theta(4)=8$: the primes up to $8$ are $2,3,5,7$, and $\gcd(r,210)=1$ is periodic modulo $210$ with $\varphi(210)=48$ residues.
\end{proof}

At $x=10^8$ the formulas give $N(10^8,2)=49\,999\,999$, $N(5\cdot10^7,4)=16\,666\,666$ and $N(2.5\cdot10^7,8)=5\,714\,284$, in agreement with the histogram below. The first three active integers $1,2,4$ account for $72\,380\,949$ of the $92\,733\,714$ integers up to $10^8$ that are not practical, and $m=6$ for a further $3\,196\,800$. \Cref{tab:hist} classifies all non-practical integers up to $10^8$ by the size of $m$, from an exhaustive factorisation of every integer.

\begin{table}[t]
\centering\small
\caption{The $92\,733\,714$ non-practical integers $n\le10^8$ by the size of their longest practical prefix $m$ (\cref{thm:decomp}), by exhaustive factorisation. No $m$ is $\ge10^4=\sqrt{10^8}$, as \cref{lem:bounds} requires.}\label{tab:hist}
\begin{tabular}{lrr}
\toprule
prefix $m$ & integers $n$ & share \\
\midrule
$m=1$ & 49\,999\,999 & 53.9\,\% \\
$m=2$ & 16\,666\,666 & 18.0\,\% \\
$m=4$ & 5\,714\,284 & 6.2\,\% \\
$m=6$ & 3\,196\,800 & 3.4\,\% \\
$m$ other, $m<10$ & 2\,397\,601 & 2.6\,\% \\
$10\le m<10^2$ & 8\,659\,814 & 9.3\,\% \\
$10^2\le m<10^3$ & 4\,041\,224 & 4.4\,\% \\
$10^3\le m<10^4$ & 2\,057\,326 & 2.2\,\% \\
\bottomrule
\end{tabular}
\end{table}

The $m<10$ rows sum to $77\,975\,350=49\,999\,999+16\,666\,666+5\,714\,284+3\,196\,800+2\,397\,601$. About $81\%$ of the non-practical integers have $m\le6$, and the integers with $m\ge10^2$ are $6.6\%$ of them. So the few leading terms of \cref{thm:formula} carry most of the mass, and the tail of the sum, which is the part that needs the sieve at the stages $i$ between $\pi(10)$ and $\pi(R)$, is small in value but large in number: at $x=10^8$ there are $966$ terms for $\theta_\sigma$, against $4$ terms that carry $81\%$.

\begin{remark}
For a random integer $n$ the prefix $m$ is a stopping time of the sequence of its prime factors, and \cref{tab:hist} is its distribution at $x=10^8$. The mass at $m=1$ is the probability $1/2$ that $n$ is odd, and the mass at $m=2$ is the probability $1/6$ that $n=2r$ with $r$ prime to $6$.
\end{remark}

\section{Other threshold functions}\label{sec:variants}

\Cref{thm:decomp,thm:formula} use (T1) and (T2) only: (T1) makes the factorisation $n=mr$ unique and (T2) makes every prefix of an active integer active. \Cref{alg:enum}, and with it \cref{alg:main}, also uses (T3) for pruning. Every function satisfying (T1)--(T3) whose value $\theta(m)$ is computed in constant time is covered; the cost is $O(X^{3/4}+z_{\max}\log\log z_{\max}+K|\cQ_\theta(X)|)$ with $z_{\max}=\max_{m\in\cQ_\theta(X)}\theta(m)$, which is the bound of \cref{thm:main} for $\theta_\sigma$ and $\theta_t$. Three remarks.

\paragraph{Further functions.} The function $\theta(m)=m+1$ defines the integers with $p_{j+1}\le n_j+1$ for all $j$; it satisfies (T1) and (T2), and (T3) because $mp\,(\theta(mp)+1)=mp\,(mp+2)$ increases with $p$, so \cref{alg:main} applies to it unchanged once $\theta$ is replaced. Likewise $\theta(m)=tm$ for every integer $t\ge2$, and the program takes the list of values of $t$ as an argument. I tabulate $t=2,\dots,9$.

\paragraph{Relations between the families.} The sets are nested in $t$: $\cA_{\theta_t}\subseteq\cA_{\theta_{t+1}}$, because $p\le tn$ implies $p\le(t+1)n$. Every $2$-dense integer is practical: if $d_1<\dots<d_\tau$ are the divisors of a $2$-dense $n$ then $d_{i+1}\le2d_i\le d_i+(1+\sum_{l<i}d_l)$ by induction, which is the form of \cref{eq:stewart} for the divisors in increasing order. For $t\ge3$ the sets are not contained in the practical integers, since $3$ is $3$-dense and odd. The computed values reflect this: $D_2(x)<P(x)$ for all $x=10^k$, $k\ge2$, and $D_3(10)=8>P(10)=5$.

\paragraph{Squarefree and primitive classes.} The sequences A265501 (squarefree practical integers), A267124 (primitive practical integers) and A380328 (squarefree $2$-dense integers) are not covered. For the squarefree classes the rough count $N$ would have to count squarefree $r$ with $\lpf(r)>z$, which is not a stage of Lucy's sieve; for the primitive class the definition involves divisors that are not prefixes. I do not know a way to treat them by \cref{thm:decomp}.

\section{Discussion}\label{sec:discussion}

\subsection{What the method does not do}

\emph{It does not list the practical integers.} The output is a count; the sum of \cref{thm:formula} counts the integers that are not practical, grouped by their longest practical prefix.

\emph{It does not beat the cost of counting primes.} The sweep is $O(X^{3/4})$ and takes the same time as Lucy's computation of $\pi(X)$ with the arrays $H$ and $L$. The queries add at most $1\%$ of the time at $X=10^{16}$. A faster routine that produces $\pi(\lfloor X/d\rfloor)$ and the stage values $S_i(\lfloor X/d\rfloor)$ for the queried pairs $(d,i)$ would reduce the cost; the stage values are the obstacle, because the combinatorial methods of Meissel--Lehmer--Deléglise--Rivat \citep{LMO,DelegliseRivat} evaluate $\pi(v)$ and the Legendre function $\phi(v,a)$ for single arguments, not for $\sqrt X/\log X$ pairs $(v,a)$ with $v=\lfloor X/m\rfloor$ and $a=\pi(\theta(m))$ at once.

\emph{It does not give the constants.} The formula is exact at each $x$, but turning the data into the constants $c$ and $c_t$ of the asymptotic law needs the error term, for which \cref{sec:results} gives numerical evidence only.

\subsection{Open questions}

\begin{enumerate}[nosep]
\item Evaluate $N(\lfloor x/m\rfloor,\theta(m))$ for all active $m$ in $O(x^{2/3+\varepsilon})$ operations. For $m\ge x^{1/3}$ the argument $\theta(m)\ge m$ exceeds $x^{1/3}$, and by \cref{lem:rough} the term is a difference $\pi(Y)-\pi(z)$ plus a correction that vanishes when $z^2>Y$; the part of the sum with $z^2>Y$ is a sum of prime counts and needs only the values of $\pi$. The part with $z^2\le Y$ is the obstacle.
\item Prove $|\cQ_\theta(x)|\le C_\theta\sqrt x/\log x$ with an explicit constant, from the structure of $\cA_\theta$, and thereby make the second term of \cref{thm:main} explicit.
\item Find the squarefree analogue of \cref{thm:formula}: a formula for the number of squarefree practical integers up to $x$ with $O(x^{3/4})$ operations.
\end{enumerate}

\section{Conclusion}\label{sec:conclusion}

I gave an exact formula, \cref{thm:formula}, for the counting functions of the practical integers and of the $t$-dense integers, in which every integer is classified by its longest prefix satisfying the criterion of Stewart and Sierpi\'nski or of Tenenbaum. The formula has $O(\sqrt x/\log x)$ nonzero terms, each a rough count, and one sweep of Lucy's sieve with queries sorted by stage evaluates all of them at all powers of ten at once, in $O(x^{3/4})$ operations. The program computes $P(10^{16})=363\,426\,240\,501\,075$ in 18 minutes and gives the new terms $P(10^{11}),\dots,P(10^{16})$ of A322257, and the terms $k=0,\dots,16$ of the counting sequences of the $t$-dense integers for $t=2,\dots,9$, among them those of A174973 and A196149.

\paragraph{Data and code availability.}
The source code and the tables are available at
\url{https://github.com/marik-11/dense_divisors}.

\appendix

\section{Reproducing the computations}\label{app:repro}

The repository \url{https://github.com/marik-11/dense_divisors} contains the following files.
\begin{itemize}[nosep]
\item \code{dense_divisors.c}: \cref{alg:enum,alg:main}. The first argument is $K$ (so $X=10^K$), the second is the number $T$ of functions: $\theta_\sigma$ and $\theta_2,\dots,\theta_T$. An optional third argument replaces $X$ by any integer $X\le10^{17}$, the range of the 32-bit fields (\cref{sec:impl}), in which case the counts are returned at $\lfloor X/10^{K-k}\rfloor$ for $0\le k\le K$. The output has, for each function, one line of counts $A_\theta(\lfloor X/10^{K-k}\rfloor)$ and one line of the sizes $|\cQ_\theta|$ at the same arguments.
\item \code{sieve_check.c}: the sieve of smallest prime factors, which tests \cref{eq:stewart,eq:tenenbaum} for every $n$ up to a given bound, used for \cref{sec:verification}.
\item \code{enum_baseline.c}: the depth-first enumeration of $\cA_\theta$, which uses no prime-counting table.
\item \code{criteria_check.py}: the comparison of \cref{eq:stewart,eq:tenenbaum} with the definitions (subset sums of the divisors, ratios of consecutive divisors).
\item \code{prefix_hist.c}: the exhaustive factorisation that classifies the non-practical integers by their longest practical prefix (\cref{tab:hist}).
\item \code{random_check.py}: the comparison with the sieve on random arguments.
\end{itemize}
The commands are
\begin{verbatim}
gcc -O2 -march=native -o dense_divisors dense_divisors.c -lm
./dense_divisors 16 9
\end{verbatim}
The last command needs $2.2$ GB. The arrays $H$ and $L$ take $12\sqrt X$ bytes, the pairs $13$ bytes each, the bit sieve $z_{\max}/16$ bytes with a 4-byte prefix count per 64 bits.

\section{Source code}\label{app:code}

The complete program follows.

\begingroup\footnotesize
\begin{verbatim}
#include <stdio.h>
#include <stdlib.h>
#include <string.h>
#include <math.h>
#include <time.h>
typedef unsigned long long u64;
typedef unsigned int u32;
#pragma pack(push,1)
typedef struct{u32 m;u32 z;unsigned char fam;}Pair;
#pragma pack(pop)
static u64 X;
static u32 R,np;
static u32 *primes;
static u64 *bits;
static u32 *blk;
static Pair *qs;
static u64 nq,qcap;
static int fam_t,curfam;
static u64 *H;
static u32 *L;
static double now(void){
  struct timespec t;
  clock_gettime(CLOCK_MONOTONIC,&t);
  return t.tv_sec+t.tv_nsec*1e-9;
}
static u64 isqrt64(u64 n){
  u64 r=(u64)sqrtl((long double)n);
  while(r*r>n)r--;
  while((r+1)*(r+1)<=n)r++;
  return r;
}
static void build_bitsieve(u64 lim){
  u64 nw=((lim>>1)+1+63)/64+1;
  bits=malloc(nw*8);
  memset(bits,0xff,nw*8);
  bits[0]&=~1ULL;
  u64 sq=isqrt64(lim);
  for(u64 i=3;i<=sq;i+=2)
    if((bits[i>>7]>>((i>>1)&63))&1)
      for(u64 j=i*i;j<=lim;j+=2*i)bits[j>>7]&=~(1ULL<<((j>>1)&63));
  for(u64 j=(lim>>1)+1;j<nw*64;j++)bits[j>>6]&=~(1ULL<<(j&63));
  blk=malloc((nw+1)*4);
  u32 c=0;
  for(u64 w=0;w<nw;w++){blk[w]=c;c+=__builtin_popcountll(bits[w]);}
  blk[nw]=c;
}
static inline u64 pi_small(u64 z){
  if(z<2)return 0;
  u64 idx=(z-1)>>1,w=idx>>6,b=idx&63;
  u64 mask=(b==63)?~0ULL:((1ULL<<(b+1))-1);
  return 1+blk[w]+__builtin_popcountll(bits[w]&mask);
}
static inline u64 qdiv(u64 n,u64 d){
  u64 q=(u64)((double)n/(double)d);
  if(q*d>n)q--;else if((q+1)*d<=n)q++;
  return q;
}
static void addpair(u64 m,u64 z){
  if(nq==qcap){qcap=qcap?qcap*2:1<<20;qs=realloc(qs,qcap*sizeof(Pair));}
  qs[nq].m=(u32)m;qs[nq].z=(u32)z;qs[nq].fam=(unsigned char)curfam;nq++;
}
static void enumerate(u64 a,u64 sg,u32 i0){
  u64 th=fam_t?(u64)fam_t*a:sg+1;
  addpair(a,th);
  for(u32 i=i0;i<np;i++){
    u64 p=primes[i];
    if(p>th||a*p>R)return;
    u64 t=1,s=1;
    int first=1;
    for(;;){
      t*=p;s+=t;
      u64 b=a*t;
      if(b>R)break;
      u64 sb=sg*s;
      u64 thb=fam_t?(u64)fam_t*b:sb+1;
      if(b*(thb+1)>X){if(first)return;break;}
      first=0;
      enumerate(b,sb,i+1);
    }
  }
}
int main(int argc,char**argv){
  int K=atoi(argv[1]);
  int T=argc>2?atoi(argv[2]):6;
  double t0=now();
  X=1;for(int i=0;i<K;i++)X*=10;
  if(argc>3)X=strtoull(argv[3],0,10);
  R=isqrt64(X);
  {
    u32 lim=R+2;
    unsigned char*c=calloc(lim+1,1);
    primes=malloc(sizeof(u32)*(lim/2+10));np=0;
    for(u64 i=2;i<=lim;i++)
      if(!c[i]){if(i<=R)primes[np++]=i;for(u64 j=i*i;j<=lim;j+=i)c[j]=1;}
    free(c);
  }
  for(int f=0;f<T;f++){curfam=f;fam_t=f?f+1:0;enumerate(1,1,0);}
  u32 zmax=R+2;
  for(u64 i=0;i<nq;i++)if(qs[i].z>zmax)zmax=qs[i].z;
  build_bitsieve(zmax);
  u32 *cnt=calloc(np+2,4),*stage=malloc(nq*4);
  for(u64 i=0;i<nq;i++){u64 st=pi_small(qs[i].z);if(st>np)st=np;stage[i]=st;cnt[st+1]++;}
  for(u32 i=1;i<=np+1;i++)cnt[i]+=cnt[i-1];
  u32 *order=malloc(nq*4);
  {
    u32 *pos=malloc((np+2)*4);
    memcpy(pos,cnt,(np+2)*4);
    for(u64 i=0;i<nq;i++)order[pos[stage[i]]++]=i;
    free(pos);
  }
  free(stage);
  H=malloc((R+2)*8);L=malloc((R+2)*4);
  for(u64 d=1;d<=R;d++)H[d]=X/d-1;
  for(u64 v=0;v<=R;v++)L[v]=v?v-1:0;
  u64 p10[24];p10[0]=1;for(int j=1;j<24;j++)p10[j]=p10[j-1]*10;
  u64 xs[24];for(int j=0;j<=K;j++)xs[j]=X/p10[K-j];
  static u64 B[16][24],Qc[16][24];
  double t1=now(),tq=0;
  for(u32 s=0;s<=np;s++){
    if(s){
      u64 p=primes[s-1],sp=L[p-1],p2=p*p;
      u64 kmax=X/p2;if(kmax>R)kmax=R;
      u64 kb=R/p;if(kb>kmax)kb=kmax;
      for(u64 k=1;k<=kb;k++)H[k]-=H[k*p]-sp;
      for(u64 k=kb+1;k<=kmax;k++)H[k]-=L[qdiv(X,k*p)]-sp;
      if(p2<=R)for(u64 i=R;i>=p2;i--)L[i]-=L[i/p]-sp;
    }
    if(cnt[s]==cnt[s+1])continue;
    double ta=now();
    for(u32 qi=cnt[s];qi<cnt[s+1];qi++){
      Pair*q=&qs[order[qi]];
      u64 m=q->m,z=q->z;
      for(int j=0;j<=K;j++){
        if(m*(z+1)>xs[j])continue;
        u64 Y=xs[j]/m,d=p10[K-j]*m;
        u64 Sv=(d<=R)?H[d]:L[qdiv(X,d)];
        B[q->fam][j]+=Sv-pi_small(z<Y?z:Y);
        Qc[q->fam][j]++;
      }
    }
    tq+=now()-ta;
  }
  double t2=now();
  fprintf(stderr,"X=%llu R=%u pairs=%llu zmax=%u prep=%.2f sweep=%.2f queries=%.2f total=%.2f\n",
          X,R,nq,zmax,t1-t0,t2-t1,tq,t2-t0);
  for(int f=0;f<T;f++){
    printf("%s",f?"dense":"practical");
    if(f)printf(" %d",f+1);
    printf(" counts");
    for(int j=0;j<=K;j++)printf(" %llu",xs[j]-B[f][j]);
    printf("\nactive");
    for(int j=0;j<=K;j++)printf(" %llu",Qc[f][j]);
    printf("\n");
  }
  printf("pi %llu\n",H[1]);
  return 0;
}

\end{verbatim}
\endgroup


\end{document}